\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm,top=26mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{tikz}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,microtype}
\definecolor{ink}{HTML}{153752}\definecolor{sea}{HTML}{09695F}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,pdftitle={When two states cease to suffice in optimal recovery with an unknown noise radius},pdfauthor={Atsuo Sadahiro}]{hyperref}
\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathbb E}\newcommand{\Var}{\operatorname{Var}}
\newcommand{\norm}[1]{\lVert #1\rVert}\newcommand{\sq}[2]{|#1|_{#2}^2}
\newcommand{\tr}{\operatorname{tr}}\newcommand{\T}{^{\mathsf T}}
\newcommand{\rad}{r_{\mathrm{max}}}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\allowdisplaybreaks
\begin{document}
\thispagestyle{plain}
\noindent{\small\color{sea}\textsc{Q-Space}\quad / \quad Optimal recovery \hfill 27 December 2026 \quad Version 1}
\par\noindent{\color{ink}\rule{\linewidth}{.7pt}}
\begin{flushleft}
{\LARGE\bfseries\color{ink}When two states cease to suffice in optimal\\[3pt] recovery with an unknown noise radius\par}
\medskip
{\large Atsuo Sadahiro}\quad\href{https://orcid.org/0009-0007-0245-0426}{\small ORCID 0009-0007-0245-0426}
\end{flushleft}
\noindent\textbf{Abstract.}
An estimator observes a noisy linear image of a point in the Euclidean unit ball. It must recover two linear quantities without knowing the noise radius. We measure error relative to the optimal worst-case error at the actual radius. For a specified six-dimensional instance and an entrywise neighborhood of its Gram matrices, we prove that the smallest number of states witnessing the optimal factor changes from two to three at a single threshold. At the central input the threshold is approximately $0.06751842627$. The optimal two-state value stays constant across the transition. The third state enters with mass of first order in the distance below the threshold, while the squared factor improves only to second order. A dual certificate localizes every improving observation. A validated continuation of three simultaneous contacts then gives a signed fourth-order remainder on an explicit interval. The proof uses integer interval arithmetic and a finite cover of observation and state coordinates.

\sect{The recovery problem}
Let $A\in\R^{5\times6}$ and $R\in\R^{2\times6}$. A state is a pair $(x,t)$ with $\norm{x}\le1$ and $l\le t\le u=1/2$. The observation $y$ satisfies $\norm{Ax-y}\le t$. Put
\[
 m(t)=\max_{\norm{x}\le1,\ \norm{Ax}\le t}\norm{Rx},\qquad h(t)=m(t)^2 .
\]
The benchmark $m(t)$ is the optimal worst-case error if the estimator is told $t$ (Lemma~\ref{lem:bench}). We ask for the smallest factor
\begin{equation}\label{eq:problem}
 G(l)=\inf_{\widehat z:\R^5\to\R^2}\ \sup_{x,t,y}
 \frac{\norm{Rx-\widehat z(y)}}{m(t)}
\end{equation}
over the admissible triples above. The estimator can depend on $l,u,A,R$. The minimization is pointwise in $y$. No measurability restriction is imposed. One must use the same output for every state consistent with $y$.

Each such state requires the output to lie in a disk of radius $G(l)m(t)$ about $Rx$. A pair of tangent disks can force the factor. But pairwise intersections do not guarantee a common point for three disks. We determine exactly when this distinction changes the optimal factor in a concrete family. The observation itself is optimized throughout.

\paragraph{Why output dimension matters.}
A scalar output gives intervals, for which pairwise intersection suffices. For a planar output the general disk expansion bound allows a gap. Section~3 gives a strict version for this recovery model. Sections~4--7 locate the first strict gap for our matrices. Sections~8--9 determine how it opens.

\newpage
\sect{Main result and scope}
Write $B=A\T A$, $C=R\T R$, $\sq{x}{B}=x\T Bx$, and similarly for $C$. The exact decimal inputs $A_0,R_0$ are printed in Appendix~\ref{app:data}. We assume
\begin{equation}\label{eq:family}
 \max\{\norm{B-A_0\T A_0}_{\max},\norm{C-R_0\T R_0}_{\max}\}\le2\cdot10^{-15},
\end{equation}
where the norm denotes the largest absolute entry. Only realizable Gram matrices are considered. The theorem concerns these finite matrices. An application to a continuous model would require a separate error bound establishing \eqref{eq:family}.

Let $G_k(l)^2$ be the maximum of $\Var(Rx)/\E h(t)$ over observations and laws on at most $k$ compatible states. Variance means expected squared Euclidean distance from the mean. Define $\rad=5.9\cdot10^{-9}$.

\begin{theorem}[Computer-assisted]\label{thm:main}
For each input in \eqref{eq:family} there are constants $g>1$ and a threshold $\tau$ in the interval $(0.06751842599,0.06751842655)$ such that for $0.001\le l\le0.09992496913117174$,
\[
 G_2(l)=g,\qquad G(l)=G_3(l),\qquad G(l)>g\ \Longleftrightarrow\ l<\tau .
\]
For $0<\rho=\tau-l\le\rad$, the squared factor $b(\rho)=G(\tau-\rho)^2$ is on a real analytic branch through $g^2$. With its Taylor coefficients $K_j$,
\begin{gather}
 .65637<K_2<.65638,\qquad -.558<K_3<-.555,\nonumber\\
 -14.77<\frac{b(\rho)-g^2-K_2\rho^2-K_3\rho^3}{\rho^4}<-13.43 .\label{eq:remainder}
\end{gather}
An optimizing law has third mass $\eta(\rho)=a\rho+O(\rho^2)$ with $5.31259<a<5.31263$. At the central input,
\[
\begin{aligned}
0.0675184262702933847033&<\tau<0.0675184262702933847035,\\
-14.096187601563&<K_4<-14.096187601562 .
\end{aligned}
\]
\end{theorem}
The central values are $g\simeq1.03989349848$, $K_2\simeq0.65637333912$, and $K_3\simeq-0.55644922508$. The quantities vary with the matrices. Equation~\eqref{eq:remainder} uses exact coefficients. Rounding the displayed values can easily dominate the remainder.

\paragraph{Context.}
Foucart and Liao study recovery with inaccurate data via intersections of ellipsoids \cite{fl} and investigate exactness of quadratic relaxations for Chebyshev centers \cite{sp}. The relation between enclosing balls and maximal variance also appears in Lim and McCann \cite{lm}. Here the normalization changes across compatible states. Our contribution is the certified support transition and its expansion for \eqref{eq:family}. At a fixed observation this is a multiplicatively weighted one-center problem with a compact index set. For finite weighted centers see Megiddo \cite{meg}. The expansion constant of a normed space concerns enlarging pairwise intersecting balls until their total intersection is nonempty \cite{gr}. Here both the centers and the weights are constrained by one linear observation and by the same benchmark function.

\newpage
\sect{Two dual descriptions}
\begin{lemma}\label{lem:bench}
The function $h(t)$ is concave in $t^2$. For $t>0$ it equals
\[
 \min\{\alpha+\beta t^2:\ \alpha,\beta\ge0,\quad \alpha I+\beta B-C\succeq0\}.
\]
The optimal error for known radius $t$ is $m(t)$.
\end{lemma}
\begin{proof}
Maximize $\tr(CZ)$ over $Z\succeq0$ with $\tr Z\le1$ and $\tr(BZ)\le t^2$. An extreme point of rank at least two admits a nonzero symmetric perturbation on its range preserving both traces, in both signs. This is impossible, so the lift is exact. A small positive multiple of $I$ gives strict feasibility, whence semidefinite duality gives the formula and concavity. For known $t$, opposite maximizers at $y=0$ force the lower bound. At any $y$, minimize $\alpha\norm{w}^2+\beta\norm{Aw-y}^2$ over $w$. The normal equation gives
\[
 \sq{x-w}{C}\le\alpha\norm{x-w}^2+\beta\norm{A(x-w)}^2
 \le\alpha\norm{x}^2+\beta\norm{Ax-y}^2.
\]
Thus $Rw$ attains the upper bound. Positivity of $m$ follows from $R\ne0$ and $t>0$.
\end{proof}

\begin{lemma}\label{lem:variance}
At a fixed feasible $y$, the squared factor is the maximum of $\Var(Rx)/\E h(t)$, attained by at most three states. For any two radii $s,t$, optimizing the pair also over $y$ gives factor
\[
 P(s,t)=\frac{2m((s+t)/2)}{m(s)+m(t)} .
\]
\end{lemma}
\begin{proof}
Minimize over $c$ the maximum of $\norm{Rx-c}^2/h(t)$ over the compact fiber. The maximum is coercive. At a minimizer, zero lies in the convex hull of gradients of active terms, since otherwise strict separation gives a common descent direction. At most three suffice in the plane. Divide their convex weights by $h(t)$ and renormalize. Then $c$ is the output mean, and averaging the active equalities gives the ratio. Conversely, the squared error about any center dominates variance in expectation. All feasible observations lie in a compact ball, so maximizing the three-point ratio gives attainment.

For two states the half-difference is feasible at $(s+t)/2$. Opposite maximizers at that radius attain the distance bound, since their observation balls intersect. The optimal weight on the second state is $m(s)/(m(s)+m(t))$, by direct maximization.
\end{proof}
In particular the problem is to certify a family of centers, one per observation, uniformly over all radii. In the remaining sections every numerical inequality refers to the reproducible tests in Appendix~\ref{app:checks}.

\newpage
\subsection*{A strict bound from the recovery constraint}
The following comparison applies in every finite output dimension. It separates the geometric question of intersecting arbitrary balls from the question for a linear recovery problem.
\begin{lemma}\label{lem:strict}
For nonzero linear output in $\R^d$ with $d\ge2$, positive lower radius and a Euclidean unit input ball in any finite dimension,
\[
 1\le G_2(l)\le G(l)<\sqrt{\frac{2d}{d+1}}\,G_2(l).
\]
For $d=1$, $G=G_2$.
\end{lemma}
\begin{proof}
At equal radii the pair factor is one. The active-gradient argument of Lemma~\ref{lem:variance} uses at most $d+1$ states by Carath\'eodory's theorem, proving the scalar claim. Choose an attaining law with $k\le d+1$ positive masses $q_i$ and write $z_i=Rx_i$, $m_i=m(t_i)$. Each pair is compatible with the same observation. Hence $\norm{z_i-z_j}\le G_2(m_i+m_j)$. With $H=\sum q_i m_i^2$ and $M=\sum q_i m_i$,
\begin{align*}
 G^2 H &=\sum_{i<j}q_i q_j\norm{z_i-z_j}^2\\
 &\le G_2^2\left(H+M^2-2\sum_i q_i^2m_i^2\right)\\
 &\le G_2^2\left(H+\left(1-\frac2k\right)M^2\right).
\end{align*}
If $k\le2$ the result follows directly. Otherwise $M^2\le H$ gives the claimed non-strict upper bound. Equality requires every $m_i$ to coincide. Let $t_{\max}$ be the largest radius in the support. All the states are then admissible at this single radius, and the known-radius center of Lemma~\ref{lem:bench} gives $\Var(Rx)\le h(t_{\max})=H$. This contradicts equality since $2d/(d+1)>1$ and $G_2\ge1$.
\end{proof}
For the plane the factor is $2/\sqrt3$. The argument does not quantify a uniform separation from it as the input matrices vary. The numerical example addresses the other end of the range, where $G/G_2$ first departs from one.

\paragraph{Relation to earlier work by the author.}
The scalar prediction problem in \cite{pred} allows changes of measurement coordinates under a budget. In \cite{euler} the optimization is over allocations in a harmonic prediction problem. Here the measurement matrix stays fixed while the unknown radius varies across states consistent with a single datum. The transition concerns the minimum support of a law attaining the normalized recovery factor. Neither earlier result is used in this proof.

\newpage
\sect{A pair and a third contact}
Use the subscript $0$ for the dual functions of Lemma~\ref{lem:bench}. On each certified branch a maximizing unit vector $f$ and positive multipliers satisfy
\begin{equation}\label{eq:kkt}
 \alpha x+\beta B(x-W)=C(x-V),\qquad
 \norm{x}^2=1,\qquad \sq{x-W}{B}=t^2 .
\end{equation}
For $W=V=0$ we check $\alpha I+\beta B-C+ff\T\succ0$. The stationarity equation gives the missing null direction, hence optimality and $h'(t)=2t\beta_0(t)$.

Write $T=(\sigma+u)/2$, $L=m(\sigma)$, $H=m(u)$, $M=m(T)$. Choose $\sigma$ near $0.09992498027$ by bracketing a root of
\[
 T\beta_0(T)(L^2+HL)=2\sigma\beta_0(\sigma) M^2.
\]
This is the stationary equation for $P(\sigma,u)$. The derivative of the left side minus the right side is negative on the full bracket (Appendix~\ref{app:audit}). With $z=f(T)$ set
\[
 p=\frac{L}{L+H},\quad g=\frac{2M}{L+H},\quad
 w=\frac{u-\sigma}{u+\sigma}z,\qquad v=(1-2p)z,\qquad y_*=Aw.
\]
The states $(z,\sigma),(-z,u)$ with weights $1-p,p$ have mean $Rv$, are compatible with $y_*$ and attain $g$. Both satisfy $\sq{x-v}{C}=g^2h(t)$. The multipliers for \eqref{eq:kkt} with $(W,V)=(w,v)$ are
\[
 (\alpha_+,\beta_+)=(2p\alpha_0(T),g^2\beta_0(\sigma)),\quad
 (\alpha_-,\beta_-)=(2(1-p)\alpha_0(T),(1-p)\beta_0(T)(\sigma+u)/u).
\]
The root equation gives $\beta_+=p\beta_0(T)(\sigma+u)/\sigma$.

\paragraph{Crossing.}
For these $w,v$, continue a third solution $X(t)$ of \eqref{eq:kkt} on $I=[.06751842,.06751843]$. It is enough that this solution be feasible. Put $Q(x)=\sq{x-v}{C}$ and $F(t)=Q(X(t))-g^2h(t)$. The endpoint tests bracket a zero $\tau$ as in Theorem~\ref{thm:main}. On $I$,
\[
 F'=2t(\beta_X(t)-g^2\beta_0(t))<-.1055,\quad Q(X(t))<.063,\quad h(t)>.058 .
\]
Mix mass $\eta=.8\rho$ at $(X(l),l)$ into the pair. The excess variance over $g^2\E h$ is exactly $\eta(F(l)-\eta Q(X(l)))$. Since the resulting denominator is below $.428$, the squared factor exceeds $g^2+.10\rho^2$ on $0<\rho\le\rad$. Feasible-set inclusion extends strict improvement to every smaller allowed $l$. We still have to exclude a better pair and other observations at the crossing.

\begin{center}
\begin{tikzpicture}[x=7.7cm,y=7.7cm,font=\small]
\definecolor{amber}{HTML}{A95115}
\begin{scope}
\clip (-.52,-.19) rectangle (.63,.307);
\foreach \x/\y/\r/\col in {-1.37517034/0/1.37517034/ink,.33600085/0/.33600085/sea,.11136895/0.224736434/.25081768/amber}{
\fill[\col,opacity=.07] (\x,\y) circle[radius=\r];
\draw[\col,thick] (\x,\y) circle[radius=\r];}
\draw[ink!60,dashed] (-.52,0)--(.60,0);
\draw[amber,dashed] (0,0)--(.11136895,0.224736434);
\end{scope}
\fill (0,0) circle[radius=1.5pt] node[below left=3pt] {$Rv$};
\fill[sea] (.336,0) circle[radius=1.4pt] node[below] {$Rz$};
\fill[amber] (.11137,0.224736434) circle[radius=1.4pt] node[right] {$RX$};
\node[ink] at (-.32,.11) {$t=u$};
\node[sea] at (.455,.11) {$t=\sigma$};
\node[amber] at (.046,.252) {$t=\tau$};
\end{tikzpicture}

\parbox{.94\linewidth}{\small\textbf{Figure 1.} Output disks at the central threshold, rotated and cropped. The disks at $u$ and $\sigma$ touch only at $Rv$. The disk at $\tau$ passes through that point with zero mass. The center $-Rz$ lies outside the frame to the left.}
\end{center}
\newpage
\sect{A center that localizes all improving observations}
Write $X=X(\tau)$ and $D(y)=\min_\pm\norm{y\mp y_*}$. The two certificate inequalities below are proved in Sections~6 and 7. We first explain their consequences.

\begin{lemma}\label{lem:center}
When $D(y)\ge.003$, there is a center $c_y$ with
\begin{equation}\label{eq:far}
 g^2h(t)-\norm{Rx-c_y}^2\ge10^{-10}
\end{equation}
for every compatible state with $.06751842\le t\le u$. When $D(y)\le.003$, for each $0\le s\le2\rad$ there is a common center $c_{y,s}$ such that throughout this same range
\begin{equation}\label{eq:near}
 g^2h(t)-\norm{Rx-c_{y,s}}^2
 \ge .001D(y)^2-.52s^2+.109\,{\bf1}_{t<\tau}(s-\tau+t).
\end{equation}
\end{lemma}

Taking $s=0$ at $l=\tau$ proves the global bound $g$, which persists for larger $l$ by inclusion. The pair remains feasible since $\sigma$ exceeds the largest allowed $l$. For $0<\rho\le\rad$ let $q=\Pr(t<\tau)$ and $J=\Var(Rx)-g^2\E h(t)$. If $J>0$, \eqref{eq:far} excludes the exterior and \eqref{eq:near} gives
\[
 J+.001D(y)^2+\norm{\E Rx-c_{y,s}}^2
 \le .52s^2+.109(\rho-s)q .
\]
Choosing $s=\rho$ and $2\rho$, respectively, yields
\begin{equation}\label{eq:local}
 D(y)<23\rho,\qquad q<20\rho,\qquad G(l)^2-g^2\le9\rho^2 .
\end{equation}
The last estimate uses $h(l)>.058$. At $s=0$, the mixture lower bound also gives $q>.053\rho$ for an optimal law.

\paragraph{Excluding every pair.}
Pairs with both radii at least $\tau$ are already bounded. For the rest cover $[.001,.067519]\times[.001,.5]$ by 35 clipped rectangles after ordering the radii. Let $r,d$ be the original rectangle center. The stored positive dual multipliers $a,b$ satisfy $aI+bB-C\succ0$. Hence
\[
 4h((s+t)/2)\le 4a+b(r+d)(s^2/r+t^2/d)
 <g^2(m(s)+m(t))^2 .
\]
The first comparison is weighted Cauchy--Schwarz. The second is checked at the four original corners. Its right side is concave in $(s^2,t^2)$ by concavity of $h$ in squared radius and monotone concavity of the geometric mean. The middle expression is affine in these variables. Lemma~\ref{lem:variance} now proves the support claims.

\newpage
\sect{Exterior certificates}
Here and below $n$ is a unit vector with $B+nn\T\succ0$. Since $A$ has five rows, it has full row rank and $AE=y,\ n\T E=0$ specifies one representative. Orthonormalize the two supplied directions in the $B$ inner product to get $d,e$. Define
\[
 p_1=d\T BE,\qquad p_2=e\T B(E-w).
\]
For a nonzero stored vector $f$ with $\sq{f}{B}>0$, scaling gives the lower bound
\begin{equation}\label{eq:witness}
 h(t)\ge h_f(t):=\sq{f}{C}\min\{1/\norm{f}^2,t^2/\sq{f}{B}\}.
\end{equation}
All endpoint tests below can use different witnesses at opposite ends. It is the true $h$ that interpolates by concavity in squared radius.

\paragraph{Outer region and central slab.}
For $\norm y\ge.325$ use $(\delta,Z,r)=(-1,\sq{E}{B},.325)$ and for $|p_1|\le.125$ use $(1,p_1^2,.125)$. Each region has one center $RUE$. On nine and eight radius intervals respectively the following form is positive definite in $(x,E)$:
\[
 a\norm{x}^2+b\sq{x-E}{B}+\delta\lambda Z-\sq{x-UE}{C}+(n\T E)^2 .
\]
The nonnegative multipliers satisfy $g^2h_f(t)-a-bt^2-\delta\lambda r^2>9.9\cdot10^{-6}$ at the endpoints. Since $\delta Z\le\delta r^2$, these yield \eqref{eq:far}.

\paragraph{Remaining observations.}
After simultaneous sign reversal if necessary, the remaining projection lies in $[.125,.325]\times[-.55,.55]$. Partition this rectangle into 40 closed rectangles with disjoint interiors. Each has one center $R(UE+v_i)$, independent of the state. For a scalar $p$ in $[a,b]$ write $S(p)=(p-a)(p-b)$. Use $S_1,S_2$ for the two projection intervals and $S_3$ for an interval of the state projection $\xi=f\T x$, with unit axis chosen separately below and above $t=.24$. In each rectangle tile both $(t,\xi)$ strips, with $-1\le\xi\le1$. For each tile set $\gamma$ to the smaller endpoint lower bound on $g^2 h(t)-bt^2$. The form
\[
\begin{aligned}
 &a(\norm{x}^2-1)+b\sq{x-E}{B}-\sq{x-UE-v_i}{C}+(n\T E)^2\\
 &\quad+\lambda S_1+\nu S_2+\kappa S_3+\eta(.003^2-\sq{E-w}{B})+\gamma
\end{aligned}
\]
has matrix strictly above $10^{-10}I$ in homogeneous coordinates $(x,E,1)$ on all 1,034 tiles. All multipliers are nonnegative. In the exterior, the term multiplied by $\eta$ is nonpositive. Substitution proves \eqref{eq:far}. Exact rational containment, disjoint interiors and equality of total areas prove coverage, including the boundaries since the unions are closed.

\newpage
\sect{Interior certificates}
Reverse signs so that $AE=y-y_*$, $n\T E=0$ and $\sq{E}{B}=D(y)^2$. Write $x_i=z,-z,X$ at radii $t_i=\sigma,u,\tau$, with multipliers $\alpha_i,\beta_i$ from \eqref{eq:kkt}. Define
\[
 Y=[z-v,X-v],\quad U=Y(Y\T CY)^{-1},\quad
 L=U\begin{bmatrix}\beta_+(z-w)\T B\\ \beta_X(X-w)\T B\end{bmatrix},
 \quad k=U\binom{0}{.0545}.
\]
Positive definiteness of $Y\T CY$ is checked. The common center is $R(v+LE+sk)$. The pair equation gives $L\T C(x_i-v)=\beta_i B(x_i-w)$ for all three contacts. The shift is perpendicular in output space to the pair. In particular $2k\T C(x_i-v)$ is zero at the pair and $.109$ at $X$. This selective first-order gain is the reason for the choice of $k$.

\paragraph{Quadratic test.}
Let $\Delta=x-x_i$ and $r=t-\sigma$ on the positive branch, $r=0$ otherwise. Use multipliers
\[
 (\alpha,\beta)^\mathsf{T}=(\alpha_i,\beta_i)^\mathsf{T}
 +W_i E+(.1225,-17.66)^\mathsf{T}r+(a'_i,b'_i)^\mathsf{T}s .
\]
Rows of $W_i$ from the certificate have absolute action bounded by $A_i|E|_B,B_i|E|_B$, respectively. The verifier checks the row bounds after adding the gauge $nn\T$. Here $J_i=(c_i+d_i)f_i f_i\T-c_i I$ with unit supplied axes, and $J_+=0$.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}\toprule
Radius interval & $A_i$ & $B_i$ & $a'_i$ & $b'_i$ & $c_i$ & $d_i$\\\midrule
$[.095,.1045]$ & .009&.28&.066&$-1.8$&0&0\\
$[.49,.5]$ & .3&2&$-.117$&.711&.019&.0065\\
$[.06751842,.095]$ & .02&6&$-.04$&$-1.6$&.005&.0025\\\bottomrule
\end{tabular}
\end{center}
With $\delta\alpha=\alpha-\alpha_i,\ \delta\beta=\beta-\beta_i$, check positivity of
\begin{align*}
 &\alpha\norm{\Delta}^2+\beta\sq{\Delta-E}{B}-\sq{\Delta-LE-sk}{C}
 -.001\sq E B+.52s^2+(n\T E)^2+\Delta\T J_i\Delta\\
 &\quad+2\delta\alpha\,x_i\T\Delta
 +2\delta\beta\big[(x_i-w)\T B(\Delta-E)-\sigma r\big]
 +(7.28g^2-\beta)r^2 .
\end{align*}
In the first and last terms containing $\alpha,\beta$ as coefficients of squares, take the lower bound for $\alpha$ and both extremes for $\beta$, with widths $.003A_i+2\rad$ and $.003B_i+4\rad$ about their $r$-dependent values. Take both endpoint values of this coefficient dependence on $r$. Keep the linear forms $\delta\alpha,\delta\beta$ exact. Affinity and monotonicity thus reduce the check to eight positive definite matrices.

\newpage
\paragraph{Radius estimates.}
For the positive branch one needs
\[
 h(t)\ge h(\sigma)+2\sigma\beta_0(\sigma)r+7.28r^2 .
\]
Take $f=f(\sigma)$ and choose $d\perp f$ with $d\T Bf=\sigma$ by projecting and scaling the supplied direction. Write $N=\norm d^2$, $O=\sq d B$, and $c=1.04$. The test verifies $O-.1045^2N>1$ and $2\sigma(c-1)>(\sigma-.095)c^2 O$. Thus
\[
 \sigma^2-t^2+2\sigma\lambda+(O-t^2N)\lambda^2=0
\]
has a root between $0$ and $cr$, by comparing signs. The normalized $f+\lambda d$ realizes radius $t$. Its loss from the dual line is $\lambda^2 d\T(\alpha_0 I+\beta_0B-C)d/(1+N\lambda^2)$ with multipliers at $\sigma$. The verified upper bound is $(\beta_0-7.28)r^2$.

On $[.49,u]$ and $[\tau,.095]$, endpoint tests using \eqref{eq:witness} imply
$g^2(h(t)-h(t_i))\ge\beta(t^2-t_i^2)$ by concavity for every admissible multiplier. Below $\tau$ the deficit is at most $.109(\tau-t)$, by integration of the verified bound $2t(g^2\beta_0(t)-\beta_X+.01800003)<.109$ on $I$. The shift contributes $.109s$ at $X$.

\paragraph{Removing the direction correction.}
Let $P$ be the left side minus the right side of \eqref{eq:near}, plus
$\alpha(\norm x^2-1)+\beta(\sq{x-w-E}{B}-t^2)$. On the gauge plane the preceding expansion proves $P+\Delta\T J_i\Delta\ge0$. A violation of \eqref{eq:near} would imply, writing $f=f_i,c=c_i,d=d_i$ and $\gamma=f\T x_i$,
\[
 c\norm{\Delta_\perp}^2+\alpha_{\min}(1-\norm x^2)<d(f\T\Delta)^2,\qquad
 f\T x< H_i:=\gamma-\frac{2(\gamma-\sqrt{d/c}\sqrt{1-\gamma^2})}{1+d/c+d/\alpha_{\min}} .
\]
Indeed $\Delta_\perp$ is orthogonal to $f$. The verified positive numerator and the unit ball force $f\T\Delta<0$. Insert the first bound into $1-\norm x^2=-2x_i\T\Delta-\norm\Delta^2$ and divide by $-f\T\Delta$ for the second.

On 17 low-radius intervals a second test uses another unit base point and axis with $c=.04$ and stored $d$. It gives a second necessary cap with $H_i+H_j+\norm{f_i+f_j}<0$, impossible in the unit ball. On the upper interval test the offending half-space directly. Seven middle intervals need no correction. Specifically, for these 50 endpoints use the left side of \eqref{eq:near} minus $.001\sq E B+.109s$, add the two constraint terms, the relevant correction, $(n\T E)^2$ and $\lambda(\sq E B-.003^2)$. On the upper interval add $.537(f_-\T x-H_-)$ instead of a correction. Homogeneous positivity at $s=0,2\rad$ suffices by concavity in $s$ and in squared radius. This proves Lemma~\ref{lem:center}.

\newpage
\sect{Continuing the optimizer}
To sharpen \eqref{eq:local}, we allow all three contacts to move. In this section the symbol $s$ denotes the positive radius, not a shift. Let
\[
 (t_+,t_-,t_X)=(s,u,\tau-\rho),\qquad (q_+,q_-,q_X)=(1-p-\eta,p,\eta).
\]
The observation is $Aw$, the mean is $Rv$, and the squared factor is $b$. Impose \eqref{eq:kkt} with $W=w,V=v$ for each $x_i$ and require
\begin{align}
 \sq{x_i-v}{C}&=b h(t_i),\qquad v=\sum_i q_i x_i,\label{eq:contact}\\
 \sum_i q_i\beta_i(x_i-w)&=0,\qquad \beta_+=b\beta_0(s).\label{eq:balance}
\end{align}
The vector balance fixes the representative along the kernel of $A$ as well. At the two moving radii include the eight equations \eqref{eq:kkt} at $W=V=0$ with independent variables $(f,\alpha_0,\beta_0)$ and substitute $\sq f C$ for $h$. At $u$ use the fixed certified value. The resulting system $\mathcal F(Y,\rho)=0$ has degree at most three. Its 56 unknowns comprise 24 contact variables, $w,v$ of dimension six each, four scalars $p,\eta,s,b$, and 16 benchmark variables.

At zero the solution $Y_0$ is the pair with the third contact at zero mass. Equation~\eqref{eq:balance} follows from the pair multipliers. Section~9 constructs a real analytic solution on $|\rho|\le\rad$ and verifies positivity of the three masses for $\rho>0$. At negative $\rho$ we use only algebraic continuation. Both benchmark branches pass the dual optimality test. Thus averaging \eqref{eq:contact} proves attainability of $b$.

\paragraph{Why the branch is global.}
The observation $Aw$ moves less than $10^{-5}$ from $y_*$. By \eqref{eq:local} any maximizer, after reflection if needed, lies within $.003$ of $Aw$. Repeat the interior test of Section~7 with $g^2$ replaced by $b$, the new contacts and multipliers, and zero shift. Use $Y=[x_+-v,x_X-v]$ in the construction of $L$ and use the corresponding two new rows. The identities
\[
 L\T C(x_i-v)=\beta_i B(x_i-w)
\]
hold on the two defining columns. The weighted sums on both sides vanish by \eqref{eq:contact}--\eqref{eq:balance}, so the identity holds at $x_-$ too. There is no deficit below the third radius since the feasible interval begins there. The eight contact and 50 endpoint tests on the full continuation enclosure give
\[
 b h(t)-\norm{Rx-R(v+LE)}^2\ge .001\sq E B
\]
at observation $A(w+E)$ in this ball. Hence $G^2=b$. This excludes competing branches without assuming global uniqueness of stationary points.

\newpage
\sect{A finite error bound}
Let $J=\mathcal F_Y(Y_0,0)$ and let $P$ be an approximate inverse with $\norm{I-PJ}_\infty<1$. Using the coefficient operator $[r^k]$, enclose
\[
 JY_k=-[r^k]\mathcal F\Big(\sum_{j<k}Y_j r^j,r\Big),\qquad 1\le k\le5 .
\]
Write $U_5(\rho)=\sum_{k=0}^5Y_k\rho^k$ and $\theta=|\rho|/\rad$. The exact residual begins at degree six and ends by degree fifteen. Bound the absolute coefficients of these ten terms componentwise, weight them by $\rad^k$ and multiply by $|P|$ to get a maximum row bound $M$. Then $\norm{P\mathcal F(U_5,\rho)}_\infty\le M\theta^6$. Throughout the box enclosing $U_5$ enlarged by $\epsilon$, bound $\norm{I-P\mathcal F_Y}_\infty$ by $L$.

\begin{center}
\begin{tabular}{@{}lccc@{}}\toprule
Input & $\epsilon$ & Upper bound for $M$ & Upper bound for $L$\\\midrule
Family \eqref{eq:family}& $10^{-36}$ & $3.11\cdot10^{-37}$ & $.000375$\\
Central matrices & $10^{-41}$ & $6.62\cdot10^{-42}$ & $.000368$\\\bottomrule
\end{tabular}
\end{center}
Since $M<(1-L)\epsilon$, the map $Y\mapsto Y-P\mathcal F(Y,\rho)$ contracts the closed ball about $U_5$ of radius $\epsilon\theta^6$ into itself. Uniform contraction gives continuity, and invertibility of the Jacobian gives real analyticity by the implicit function theorem. The mass coefficient at order one, obtained from the $\eta$ component of $Y_1$, lies in $(5.31259,5.31263)$. The verifier bounds all higher contributions to $\eta/\rho$ by their absolute sum plus $\epsilon/\rad$.

\paragraph{An envelope identity.}
Differentiate the three contact equalities before taking their weighted sum. The terms in $v'$ and $w'$ vanish by the mean and balance equations. The term in $s'$ vanishes by the last equation in \eqref{eq:balance}. The active lower endpoint therefore gives
\[
 \left(\sum_i q_i h(t_i)\right)b'
 =2(\tau-\rho)\,\eta\big[b\beta_0(\tau-\rho)-\beta_X\big],
\]
where $\eta$ is the third mass. In particular $b'(0)=0$ and
$K_2=\eta'(0)(-F'(\tau))/(2[(1-p)h(\sigma)+p h(u)])$. Comparing coefficients through degree four gives a second enclosure for $K_2,\ldots,K_5$. Intersecting the two enclosures and using
\[
 \left|\frac{b-g^2-K_2\rho^2-K_3\rho^3}{\rho^4}-K_4\right|
 \le |K_5|\rad+\epsilon/\rad^4
\]
proves \eqref{eq:remainder}. This completes the proof of Theorem~\ref{thm:main}. The absolute truncation error is below $1.8\cdot10^{-32}$ on the certified interval. The width is a lower bound on the range of validity, not a maximal continuation radius.

\appendix
\newpage
\sect{Exact instance}\label{app:data}
The following entries are finite decimals. Each block gives two columns of the stacked matrix. Rows 1 through 5 belong to the observation map and rows 6 and 7 to the target map. The two matrices have a common column coordinate system. These are the defining data for the finite example. Code labels refer to a research sequence and carry no mathematical assumptions.
\begin{center}\small\begin{tabular}{@{}crr@{}}\toprule Row & Column 1 & Column 2\\\midrule
1 & $-0.127115859934562384643075509076052934$ & $-0.0978021679440317564012845684547105762$\\
2 & $-0.0172013722659297838191466806043049447$ & $0.185773901640069221127094032825180652$\\
3 & $-0.219269675947575297040794785992269485$ & $-0.321493162405226075757911972189342384$\\
4 & $-0.165493490739290528487783600742996545$ & $0.273940991678553929178057111497520818$\\
5 & $0.325000593294200146313381908538163727$ & $0.137605707810157454218313747080843738$\\
\midrule
6 & $-0.251381244258237699507043890686229583$ & $-0.992880609648800956755714701650140311$\\
7 & $-0.167859779978871865725037380191566659$ & $0.807646349234904329445588450257624436$\\
\bottomrule\end{tabular}\end{center}
\begin{center}\small\begin{tabular}{@{}crr@{}}\toprule Row & Column 3 & Column 4\\\midrule
1 & $0.141903227701432735192679672539698885$ & $0.0333534074641077922782845252601448246$\\
2 & $-0.199816675097570296560040371472857273$ & $-0.0865553739032505803377516514605954227$\\
3 & $-0.308000323073708929805802884827186641$ & $0.0561293867486590840631528279753218789$\\
4 & $0.0524070678102433302960276706551005658$ & $-0.0507826828231046520845599536861636236$\\
5 & $-0.0655798762006725176784022910040295574$ & $-0.239563813854164623140052495154875278$\\
\midrule
6 & $0.210554838009487667578934607760275447$ & $0.360693119654381085877173635445405303$\\
7 & $0.573065967645275018003964577658024232$ & $-0.0822410246981146760411112103109252339$\\
\bottomrule\end{tabular}\end{center}
\begin{center}\small\begin{tabular}{@{}crr@{}}\toprule Row & Column 5 & Column 6\\\midrule
1 & $-0.210337626953214253692310439871423123$ & $0.000912702314903098438090498370796669309$\\
2 & $-0.133826074563378075569784347234291366$ & $-0.336813250930323440977332342503307682$\\
3 & $-0.0590284418693455572384456729649451121$ & $0.296571285355861772683054955198939914$\\
4 & $-0.0279928221585581254652716272385776512$ & $0.0514769857431595476165828689784933305$\\
5 & $-0.286068111969285816598236184649350462$ & $0.162461118338189283487695989078623224$\\
\midrule
6 & $-0.14816089959245183489661884056208536$ & $0.559528080486434453693632823794582742$\\
7 & $-0.21458678897426904617045900918199966$ & $-0.0868106055682783019199714550615955735$\\
\bottomrule\end{tabular}\end{center}

\paragraph{Reading the numerical results.}
The nominal matrices specify a reproducible instance independently of their origin in a finite Q-Space calculation. The tolerance in \eqref{eq:family} applies after forming the two Gram matrices, not to the entries above. One may rotate both input coordinate systems by the same right orthogonal transformation before checking \eqref{eq:family}, since a change of variables preserves all factors.

At the central input the normalized gain $(G^2-g^2)/\rho^2$ tends to about $.65637$. At the far end of the certified interval the gain in $G^2$ is only about $2.28\cdot10^{-17}$. This scale explains why the proof tracks the coefficients and residuals instead of subtracting two rounded objective values.
\newpage
\sect{Reproducibility and certificate map}\label{app:checks}
The supplement supplies the exact decimals, candidate multipliers, directions, centers, geometric covers and verification programs. All acceptance decisions use integer or rational bounds. The main checks use a $10^{-58}$ grid for midpoints and radii. Inverses computed as numerical proposals enter proofs only after residual checks. Square roots use integer square roots with outward bounds. For a symmetric matrix with midpoint $M$ and entrywise error $D$, an integer lower triangular change of basis $T$ is selected with nonzero diagonal. In each row the diagonal of $TMT\T$ must exceed the sum of the absolute off-diagonals plus the row sum of $|T|D|T|\T$.

For \eqref{eq:kkt}, the verifier uses the map $x\mapsto x-Pf(x)$ on a box of radius $10^{-5}$ about each seed, checking that the preconditioned residual plus the Lipschitz bound times the radius is strictly smaller than the radius. Six enclosure refinements use the exact midpoint secant identity for quadratic equations. Objective values are evaluated with the equality-constrained Lagrangian. The scalar brackets for $\sigma$ and $\tau$ use continuous branches with common seeds. The uniform bracket for $\sigma$ has half-width $1.5\cdot10^{-12}$ about the stored decimal.

\begin{center}\small
\begin{tabular}{@{}lp{10.9cm}@{}}\toprule
Verifier & Mathematical role and main data fields\\\midrule
C149 & Sections 4--7. \texttt{base}, \texttt{start} initialize the branches. \texttt{pairs} contains the 35 pair rectangles in millionths. \texttt{remote} and \texttt{global} give the exterior tests. \texttt{axis}, \texttt{z}, \texttt{weights}, \texttt{other} define the interior tests.\\
C151 & Sections 8--9. The same data supply the moving contact tests. The polynomial coefficients and their interval bounds are regenerated. Run once for the family and once with \texttt{--center}.\\
C150 & Optional cross-check by constrained tangent equations, also reporting fixed-observation coefficients. Its output is not required to prove the theorem.\\\bottomrule
\end{tabular}
\end{center}
From \texttt{anc/}, run \texttt{python -I -S verify.py}. The script runs all four checks and compares all output tables with the archived versions. A passing rerun checks reproducibility. It does not constitute independent peer review.

\paragraph{What can fail.}
A successful search for a feasible three-point law gives only a lower bound. The exterior cover excludes better distant observations. The interior bounds use one center for every state on a fiber. Allowing that center to depend on the tile in the state variable would invalidate the passage to variance. In the data file the center map and translation belong to the observation cell, outside its list of radius and state tiles. The replay checks each tile against this same map.

\newpage
\sect{Additional audit checks}\label{app:audit}
\paragraph{Root selection.}
Write $t=(s+u)/2$ and $\Phi(s)=t\beta_0(t)(h(s)+H m(s))-2s\beta_0(s)h(t)$ with $H=m(u)$. The program \texttt{audit/roots.py} differentiates the benchmark stationarity equations, using a linear solve with the same bordered Jacobian. It evaluates
\begin{align*}
\Phi'(s)={}&\tfrac12(\beta_0(t)+t\beta_0'(t))(h(s)+H m(s))\\
&+t\beta_0(t)(2m(s)+H)s\beta_0(s)/m(s)\\
&-2(\beta_0(s)+s\beta_0'(s))h(t)-2s\beta_0(s)t\beta_0(t).
\end{align*}
The interval lies in $(-1.177,-1.176)$. This selects one root in the verified bracket. It does not assert that the pair objective has no other stationary points elsewhere.

\paragraph{Second test of positive definiteness.}
The program \texttt{audit/alternate.py} replaces the congruence test in the four runs. For a symmetrized, integer-scaled interval matrix $M\pm D$ it checks the leading principal minors of $M$ by fraction-free elimination. It verifies $MW=dI$ over the integers for $d>0$, and finds a positive integer vector $w$ with $|W|Dw<dw$ componentwise. For every admissible symmetric error $E$, the weighted maximum norm of $M^{-1}E$ is then less than one. The path $M+tE$ stays nonsingular for $0\le t\le1$, preserving positive definiteness. The four runs made 1,223, 79, 79 and 40 calls respectively, including repeated matrices. The interval construction is shared, so this check covers only the matrix decision step.

\paragraph{Rejection tests.}
With temporary inputs, \texttt{audit/negative.py} checks rejection of a missing rectangle, a duplicated rectangle, a negative dual multiplier and disabled assertions. These controls do not exhaust possible transcription or software errors.

\paragraph{Author and software disclosure.}
Generative AI produced most of the text and assisted with mathematical derivations, verification programs and editing. The numerical checks described above are internal reproducibility tests.

\end{document}